\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Sharp genus bounds for unlikely strata from abelian three-point covers},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\PP}{\mathbb P}
\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\cO}{\mathcal O}
\newcommand{\cA}{\mathcal A}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Sharp genus bounds for unlikely strata\\from abelian three-point covers}
\author{Christopher D. Long}
\date{1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
In every genus \(g\ge2\) we determine the primes for which all abelian
three-point covers of genus \(g\) are ordinary. In prime genus
\(g\ge5\) there are two exceptional residue classes. The second
gives counterexamples to both predictions in Schmidt's Conjecture 1.3
for covers of each prime genus at least \(19\). Outside the ordinary
classes, a single cover over \(\FF_p\) has both Newton and
Ekedahl--Oort strata of codimension greater than \(3g-3\) whenever
\(g\ge154\). For the Ekedahl--Oort condition alone \(g\ge74\)
suffices. Both bounds are optimal. We prove a uniform estimate for
the \(a\)-number by Fourier analysis on character groups. In genus
at least \(2000\) every nonordinary tame cover in the family satisfies
both conditions. Two exact computations treat the finite range.
\end{abstract}

\section{The exceptional primes}

Throughout, a cover means a smooth projective geometrically connected
curve with a geometrically abelian Galois map to \(\PP^1\), branched
at exactly three geometric points. A cover over \(\FF_p\) has its
curve and map defined over that field. The deck transformations may
require an extension. Both ordinarity and the strata of the Jacobian
are taken geometrically. Following Schmidt \cite[Definition~1.1]{Sch},
call a Newton polygon or an Ekedahl--Oort type \emph{unlikely} if its
stratum in \(\cA_g\) has codimension greater than \(3g-3\).

Let \(M_g\) be the least common multiple of the exponents of all the
groups of such covers in characteristic zero. Equivalently we use all
finite abelian groups \(G\) with a generating triple of nonzero
elements \(a,b,c\) satisfying
\begin{equation}\label{rh}
 a+b+c=0,\qquad
 2g-2=N-\frac{N}{\ord(a)}-\frac{N}{\ord(b)}-\frac{N}{\ord(c)},
 \qquad N=|G|.
\end{equation}
This convention gives a modulus independent of \(p\). It records all
possible tame inertia data before removing the exponents divisible by
\(p\). We write \(E_g\) for the following subset of the units modulo
\(M_g\). It contains \(1\) in every genus. Its only additional members
are
\begin{itemize}
\item \(91\bmod 120\) when \(g=2\), and
\item the unique class congruent to \(-1\bmod g\) and to
\(1\bmod (M_g/g)\) when \(g\ge5\) is prime.
\end{itemize}
The moduli in the second case are coprime by Lemma~\ref{prime}.

\newpage
\begin{theorem}\label{main}
For each \(g\ge2\) and each prime \(p\), the following statements hold.
\begin{enumerate}
\item If \(p\bmod M_g\) belongs to \(E_g\), every cover of genus \(g\)
over \(\overline{\FF}_p\) is ordinary.
\item Otherwise there is a tame cover of genus \(g\) over \(\FF_p\)
which is nonordinary. For \(g\ge74\) it can be chosen to have unlikely
Ekedahl--Oort type. For \(g\ge154\) it can be chosen to have both
unlikely Ekedahl--Oort type and unlikely Newton polygon.
\end{enumerate}
Neither of the two lower bounds on \(g\) can be decreased, even if
one asks for the Newton condition separately or allows the cover to
be defined over \(\overline{\FF}_p\).
\end{theorem}

For example, for each fixed prime \(p\) both conditions hold
simultaneously in every genus \(g\ge154\) with \(p\le2g+1\).
For fixed \(g\ge154\), the density among primes for this simultaneous
existence is
\[
 1-\frac{1+\mathbf 1_{\{g\ {\rm prime}\}}}{\varphi(M_g)}
\]
by the prime number theorem in arithmetic progressions. The same
density holds for the Ekedahl--Oort condition alone from genus \(74\)
onwards.

We read Schmidt's Conjecture~1.3 \cite{Sch} in the fixed-genus
sense of the computations in \cite[\S\S1.1 and 3]{Sch}. Both
witnesses are to have the specified genus \(g\). It predicts
existence for the two conditions, possibly on different covers, for
\(g\ge18\) whenever \(p\not\equiv1\pmod{M_g}\). For each prime genus \(g\ge19\), the
second ordinary class gives counterexamples of positive density. For
instance \(M_{19}=1244880\) and \(917281\) is a prime in this class.
One can check this instance by trial division up to \(957\) for
primality and by the computation in Section~\ref{finite} for the
exponents. Modulo \(19\) the prime is \(-1\), while
\(917281=1+14\cdot65520\) and \(65520=M_{19}/19\).
The two sharpness examples in Section~\ref{sharp} give a different obstruction. They
admit nonordinary covers, yet the codimension can be too small.

Our argument builds on the description of these covers used by
Booher and Pries \cite{BP} and Schmidt \cite{Sch}. A finite Fourier transform on the character
group detects nonordinarity and gives a quantitative estimate
for each individual cover. The key step rules out simultaneous
cancellation at six frequencies. A count of cyclic triples
then identifies the exceptional multipliers. The result
gives no general assertion of supersingularity. In particular, the
ordinary exceptions impose no restriction on curves outside the
family under consideration.

\section{Covers and ordinary progressions}

The standard tame inertia description \cite[\S2.1]{BP} gives
\eqref{rh}. For clarity, if \(G\) has exponent \(m\), send the
standard generators of \((\ZZ/m\ZZ)^2\) to \(a,b\). In characteristic
prime to \(m\), the cover with coordinate functions satisfying
\(u^m=x,\ v^m=1-x\) has this rank-two group over an algebraic closure.
The kernel of the indicated surjection acts by multiplying \(u,v\)
by roots of unity. It is stable under Frobenius since Frobenius acts
on the group by multiplication by \(p\). Its quotient therefore gives
a cover over \(\FF_p\) with the prescribed triple. Conversely every
tame cover arises in this way over the algebraic closure, as follows
also from Kummer theory with branch points \(0,1,\infty\).
In characteristic \(p\) a tame abelian cover has order prime to \(p\),
since otherwise its nontrivial maximal \(p\)-quotient would be
unramified over \(\PP^1\).

\begin{lemma}\label{order}
Every triple in \eqref{rh} has \(2g+1\le N\le4g+4\). The exponents
\(2g+1\), \(2g+2\) and \(4g\) all occur. Every prime factor of \(M_g\)
is at most \(2g+1\).
\end{lemma}
\begin{proof}
Write \(i\le j\le k\) for the indices of the inertia groups.
Any two inertia generators generate \(G\), so \(jk\le N\) and even
\(jk\mid N\). Also \(k\le N/2\) and \(N=2g-2+i+j+k\).
If \(N\ge16\), then \(3\sqrt{N}\le N/2+4\). For \(k\le\sqrt N\)
this bounds the sum of the indices. Otherwise the sum is at most
\(k+2N/k\), with the same bound by convexity on
\([\sqrt N,N/2]\). This proves the claimed range except possibly
when \(g=2\) and \(13\le N\le15\). In these three cases the largest
possible index sums with \(jk\le N\) are at most \(3,11,11\),
respectively, less than \(N-2\).

Take the cyclic triples \((1,1,-2)\) at the first two exponents
and \((1,2g-1,2g)\) at the third. If a prime \(q>2g+1\) divided a
group order then \(2q>4g+4\), so \(N=q\). All three indices would
be one and \(q=2g+1\), a contradiction.
\end{proof}

\begin{lemma}\label{prime}
If \(g=\ell\ge5\) is prime and \(\ell\mid N\), the group is cyclic.
The possibilities for \((N;i,j,k)\) are
\[
 (3\ell;1,1,\ell),\qquad (4\ell;1,1,2\ell).
\]
In particular \(\ell\mid M_\ell\) and \(\ell^2\nmid M_\ell\).
\end{lemma}
\begin{proof}
Lemma~\ref{order} gives \(N=3\ell\) or \(4\ell\). At most one
index can be divisible by \(\ell\) since \(jk\mid N\). If none is,
the indices divide \(3\) or \(4\), respectively. For \(3\ell\)
their sum \(\ell+2\ge7\) would force two threes. For \(4\ell\) their
sum \(2\ell+2\ge12\) would force three fours. Both violate
\(jk\mid N\). Thus \(k\) is a multiple of \(\ell\). In the second
case \(k=\ell\) would require \(i+j=\ell+2\) with \(i,j\mid4\),
impossible also for \(\ell=5\). The sums now give the asserted
triples, and index one implies cyclicity. Finally \(4\ell\) occurs.
\end{proof}

\section{Counting the changes under Frobenius}

Choose compatible roots of unity so that character values can be
written additively in \(\QQ/\ZZ\). For \(\chi\in\widehat G\) set
\[
 t_0=\{\chi(a)\},\qquad t_1=\{\chi(b)\},\qquad
 t_\infty=\{\chi(c)\},
\]
using representatives in \([0,1)\). Call \(\chi\) active if all
three entries are nonzero. Let \(H\) consist of the active characters
with \(t_0+t_1+t_\infty=1\). The others among the active characters
form \(-H\). For a unit \(u\bmod m\), put
\[
 A(u)=\#\{\chi\in H:u\chi\in -H\}.
\]

The character calculation below is also accessible through the
description of Frobenius and Verschiebung for Fermat curves by
Pries and Ulmer \cite[\S5.8 and Theorem~5.9]{PU} by passing to
invariants. See also Schmidt \cite[Theorem~2.9]{Sch} and the
description of the ordinary type for a prescribed signature by
Lin, Mantovan and Singhal \cite[\S2.3.1]{LMS}.
We include a proof on coherent cohomology.

\begin{lemma}\label{rank}
We have \(|H|=g\). If \(p\nmid m\), the \(a\)-number of the cover is
\(A(p)\). In particular if multiplication by \(p\) permutes the
inertia triple as a multiset, the cover is ordinary. If
\(p^2\equiv1\bmod m\), its \(p\)-rank is \(g-A(p)\).
\end{lemma}
\begin{proof}
For each nontrivial character we can
pass to the cyclic quotient by its kernel. Indeed the cohomology of
the structure sheaf of the quotient pulls back to the invariant part
of \(H^1(X,\cO_X)\), by finiteness and exactness of invariants.
The pullback commutes with Frobenius. On the cyclic quotient use the
equation \(y^n=x^\alpha(1-x)^\beta\). For the character of \(y^j\)
the three fractions are the fractional parts of
\(j\alpha/n,j\beta/n,-j(\alpha+\beta)/n\). On the affine line a
generator of the eigensheaf is
\[
 w_j=\frac{y^j}{x^{\lfloor j\alpha/n\rfloor}
                       (1-x)^{\lfloor j\beta/n\rfloor}} .
\]
Indeed its orders at finite branch points, divided by the respective
ramification indices, lie in \([0,1)\). At infinity the corresponding
order is \(-t_0-t_1\). The eigensheaf is thus
\(\cO_{\PP^1}(-s\infty)\) with \(s=\lceil t_0+t_1\rceil
=t_0+t_1+t_\infty\). Only \(s=2\) contributes to \(H^1\), with
one basis class \(w_j/x\) on the standard two-chart cover of \(\PP^1\).
The trivial character contributes nothing. This gives \(|-H|=g\).

Frobenius carries this class to the character \(pj\). If the target
also has \(s=2\), the coefficient of its basis class is
\[
 [x^{p-1}]\, x^{\lfloor p t_0\rfloor}(1-x)^{\lfloor p t_1\rfloor}.
\]
This follows by taking the \(p\)-th power, dividing by \(w_{pj}\)
and retaining the term of degree \(-1\). The three floors sum to
\(2p-2\), and each is between zero and \(p-1\). Hence the required
binomial coefficient is nonzero modulo \(p\). The corank on
\(H^1(\cO_X)\) is exactly \(A(p)\) by negation. By duality with
Cartier this is the \(a\)-number, and the stable rank is the \(p\)-rank
\cite[Lemma~4.10]{Pr}. A permutation of the inertia triple preserves
the sum, giving ordinarity. When \(p^2\equiv1\bmod m\), all nonzero
maps here are on orbits contained in \(-H\), so the rank is stable.
\end{proof}

\begin{proposition}\label{ordinary}
If \(p\bmod M_g\in E_g\), then \(p>2g+1\) and every cover of genus
\(g\) in characteristic \(p\) is ordinary.
\end{proposition}
\begin{proof}
The class \(1\) and the extra prime-genus class for \(g\ge5\) are
\(1\bmod(2g+2)\) by Lemma~\ref{order}. The genus-two class also
forces \(p>2g+1\). An automorphism of order \(p>2g+1\) is impossible.
Indeed the quotient has genus \(b<g\). Each local different exponent
is a multiple of \(p-1\) by the ramification group formula. Thus
Riemann--Hurwitz gives \(p-1\mid 2(g-b)\), a contradiction. In
particular all covers here are tame.

In the class \(1\bmod m\) apply Lemma~\ref{rank}. For the extra
prime-genus class only the two orders of Lemma~\ref{prime} remain.
Take \(a,b\) to be units in \(\ZZ/N\ZZ\). Modulo \(g\), \(c=0\)
and \(a=-b\). For \(N=3g\) all three entries are nonzero modulo \(3\)
so \(a=b\bmod3\). For \(N=4g\), \(c=2\bmod4\) and \(a,b\) are odd
with sum \(2\bmod4\), so \(a=b\bmod4\). In both cases \(p\) exchanges
\(a,b\) and fixes \(c\).

For \(g=2\), testing the indices in Lemma~\ref{order} with the
pairwise generation condition gives candidate exponents
\(4,5,6,8,10\). The case \(4\) would require three elements of
order four summing to zero in \(\ZZ/4\ZZ\times\ZZ/2\ZZ\), impossible
by parity. At exponent \(8\), the only case requiring attention, the
group is cyclic of order \(8\), with
indices \(1,1,4\). Its triple is \((1,3,4)\) after normalization, and
\(91\equiv3\bmod8\) gives the same exchange.
\end{proof}

\begin{lemma}\label{strata}
For a principally polarized abelian variety of dimension \(g\) with
\(a\)-number \(A\), the codimensions of its Newton and Ekedahl--Oort
strata satisfy
\begin{equation}\label{bounds}
 c_{\rm N}\ge\left\lfloor\frac{(A+1)^2}{4}\right\rfloor,\qquad
 c_{\rm EO}\ge\frac{A(A+1)}2 .
\end{equation}
If the \(p\)-rank is \(g-A\), both are equalities.
\end{lemma}
\begin{proof}
Write \(\xi\) for the lower convex Newton polygon with endpoints
\((0,0),(2g,g)\) and \(\nu\) for the final type. The dimension
formulas and the description of the final type
\cite[Lemma~3.14 and Theorems~6.10--6.11]{Pr} give
\[
 c_{\rm N}=\sum_{i=1}^g\lceil\xi(i)\rceil,\qquad
 c_{\rm EO}=\sum_{i=1}^g(i-\nu_i),\qquad
 \nu_i\le\min(i,\nu_g)=\min(i,g-A).
\]
This gives the second inequality.

We claim \(A\le2\xi(g)\). Filter the \(p\)-divisible group over the
algebraic closure by its slopes
\cite[remark following Definition~8.1]{CO}. The \(a\)-number is
subadditive in short exact sequences by left exactness of
\(\operatorname{Hom}(\alpha_p,-)\). On a factor of dimension \(d\)
and height \(h\) it is at most \(\min(d,h-d)\), since for the
covariant Dieudonn\'e module \(D\) it equals
\(\dim D/(VD+FD)\), and \(D/VD,D/FD\) have dimensions \(d,h-d\)
by \(FV=p\) \cite[Definition~4.29, Theorem~4.33 and
Proposition~4.35]{CO}. Summing the bounds gives \(2\xi(g)\) by slope symmetry.
Every slope up to \(g\) is at most \(1/2\), whence
\[
 c_{\rm N}\ge\sum_{j=1}^{A}\left\lceil\frac j2\right\rceil
             =\left\lfloor\frac{(A+1)^2}4\right\rfloor .
\]
If the \(p\)-rank is \(g-A\), then \(\nu_i=i\) through \(g-A\)
and \(\nu_i=g-A\) afterwards. Also the first \(g-A\) slopes vanish,
forcing all the remaining slopes up to \(g\) to equal \(1/2\).
\end{proof}

\section{A uniform Fourier estimate}

Call an inertia generator full if its order is \(N\), so its presence
forces \(G\) to be cyclic. For \(t\in\QQ/\ZZ\) let \(B(t)=\{t\}-1/2\) if \(t\ne0\)
and \(B(0)=0\). Define
\[
 f(\chi)=B(\chi(a))+B(\chi(b))+B(\chi(c)).
\]
This is \(-1/2\) on \(H\), \(1/2\) on \(-H\) and zero elsewhere.
For a unit \(u\bmod m\) put \(D(\chi)=f(\chi)-f(u\chi)\). Thus
\begin{equation}\label{fourier}
 \big|\widehat D(y)\big|\le \frac1N\sum_\chi |D(\chi)|
           =\frac{2A(u)}N \qquad (y\in G),
\end{equation}
where the Fourier coefficient uses the phase
\(\exp(-2\pi i\chi(y))\) and normalized counting measure.
If \(x\) has order \(n\), the transform of \(B(\chi(x))\) is supported
on \(\langle x\rangle\). It vanishes at zero and at \(y=kx\),
\(1\le k<n\), its value is
\begin{equation}\label{cot}
 \frac1n\sum_{j=1}^{n-1}\left(\frac jn-\frac12\right)
       e^{-2\pi i jk/n}=\frac{i}{2n}\cot\frac{\pi k}n.
\end{equation}
This follows by summing the geometric series and its derivative.

\begin{theorem}\label{FourierLemma}
For any triple in \eqref{rh} with \(g\ge2\) and any unit \(u\bmod m\),
\(A(u)=0\) if and only if \(u\) permutes the inertia triple as a
multiset. If \(g\ge2000\), then
\begin{equation}\label{quant}
 A(u)>0\quad\Longrightarrow\quad A(u)\ge N/(8\pi).
\end{equation}
\end{theorem}
\begin{proof}
A permutation preserves \(H\). Suppose \(u\) does not permute the
triple. If no generator is full, take any \(x\) among them moved by
\(u\). Such an \(x\) exists by generation. No other inertia subgroup
contains \(x\), since any pair generates \(G\). If just one generator
is full, take it for \(x\), with the same property. In either case
\(n=\ord(x)\ge3\). At \(y=x\) only the two terms from \(x,ux\)
contribute to \(\widehat D\). Since the inverse of \(u\bmod n\) has
representative at least two, the magnitude is at least
\[
 \frac{1}{2n}\left(\cot\frac{\pi}{n}-\cot\frac{2\pi}{n}\right)
 =\frac{1}{2n\sin(2\pi/n)}\ge\frac{1}{4\pi}.
\]
This gives the result by \eqref{fourier}.

Suppose at least two generators are full. Then \(m=N\).
At a frequency of order \(m\) we need only consider the full entries
of the list
\[
                     a,b,c,-ua,-ub,-uc ,
\]
using the oddness of \(B\). Cancel opposite pairs. The original
triple contains no opposite pair, since its third entry would be zero.
Thus complete cancellation would mean that \(u\) permutes the full
entries, hence the whole triple by the sum relation. We are left
with a nonempty list of distinct elements \(x_i\) up to sign,
with positive multiplicities \(b_i\) of sum at most six.

At a fixed frequency \(y\) of order \(m\), write \(y=r_i x_i\)
with \(-m/2<r_i<m/2\). These \(r_i\) are units distinct up to sign.
By Okada's theorem \cite[p.~341, \(k=1\)]{Ok} the cotangents
\(\cot(\pi r_i/m)\) are linearly independent over \(\QQ\).
Thus \(\widehat D(y)\ne0\) by \eqref{cot}, proving the criterion.

We give a separate quantitative argument for \(g\ge2000\), so
\(m\ge4001\). Suppose \(A(u)<m/(8\pi)\). By \eqref{fourier}, at
each frequency \(y=x_i\) the magnitude of \(\widehat D(y)\)
is less than \(1/(4\pi)\). Divide the coefficient by
\(\sqrt{-1}\,\cot(\pi/m)/(2m)\).
The normalized sum is real of absolute value less than \(51/100\),
since \(\sin(\pi/m)\le\pi/m\) and \(\cos(\pi/m)>99/100\).
Its contribution from \(x_i\) is \(b_i\). A negative contribution
from \(x_j\) requires \(x_i=-k x_j\) with \(2\le k<m/2\),
and its magnitude is at most \(b_j/k\), since \(t\cot t\)
decreases for \(0<t\le\pi/2\). It follows that for each \(i\)
\begin{equation}\label{neg}
        \sum_{j,k:\ x_i=-k x_j,\ 2\le k<m/2} b_j/k
                       > b_i-51/100 .
\end{equation}

From each \(i\) draw an arrow to the \(j\) giving the least
\(k=k_i\) in this sum. Such a \(k_i\) exists and \(k_i\le10\),
since \(5/11<49/100\). Following two arrows from \(i\) gives a
vertex at positive multiplier \(k_i k_j\) between \(4\) and \(100\).
It is distinct from \(i\) and gives no negative contribution at \(i\).

In fact all multiplicities are one. Take a vertex of largest
multiplicity \(b\). If \(b\ge3\), the sum in \eqref{neg} is at most
\((6-b-1)/2\) because the two-step vertex is excluded. If \(b=2\),
at most three copies remain for the sum and at most two can have
\(k=2\), giving at most \(1+1/3\). Both bounds are impossible.
Thus at any vertex at most four distinct integers \(k\) contribute.
Since \(1/7+1/8+1/9+1/10<49/100\), every \(k_i\le6\).

Follow arrows around a directed cycle. Its length is at least five,
since a shorter cycle would give a signed product congruent to one
modulo \(m\) with absolute value between \(2\) and \(6^4<m-1\).
At a vertex \(i\) on the cycle the vertices two and four steps ahead
have positive multipliers at most \(6^4<m/2\). The third has
negative multiplier of magnitude at least \(4k_i\) and at most
\(6^3<m/2\). Besides the first and third vertices ahead there is at
most one further term in \eqref{neg}. Hence
\[
        \frac{49}{100}<\frac{1}{k_i}+\frac{1}{4k_i}+
                               \frac{1}{k_i+1}.
\]
Thus each multiplier on the cycle has \(k_i\le4\).
Now \(4^5<m-1\) forces the cycle to have length six.
The fifth vertex ahead has multiplier of magnitude between
\(32\) and \(4^5<m/2\), so the last term in the upper bound can be
replaced by \(1/32\). This forces every \(k_i=2\), contradicting
\(2^6<m-1\). This proves \eqref{quant}.
\end{proof}

\begin{corollary}\label{alllarge}
In genus \(g\ge2000\) every nonordinary tame cover has both unlikely
Newton polygon and unlikely Ekedahl--Oort type.
\end{corollary}
\begin{proof}
By Lemmas~\ref{order} and~\ref{rank} and Theorem~\ref{FourierLemma},
the \(a\)-number exceeds \(g/(4\pi)\). Both codimensions in
\eqref{bounds} therefore exceed \(g^2/(64\pi^2)>3g-3\).
\end{proof}

\begin{proposition}\label{large}
Theorem~\ref{main} holds for \(g\ge2000\).
\end{proposition}
\begin{proof}
By Corollary~\ref{alllarge} it suffices to prove that if every tame
cover is ordinary, then \(p\bmod M_g\in E_g\). Suppose this ordinarity
condition holds.
If \(p\mid M_g\), then \(p\le2g+1\) by Lemma~\ref{order}. Use
\(m=2g+2\) unless \(p\mid 2g+2\), in which case use \(m=2g+1\).
In either case \(p\) is a unit different from one modulo \(m\).
At both exponents the cyclic triple \((1,1,-2)\)
cannot be preserved by a nonidentity multiplier, contrary to
Theorem~\ref{FourierLemma}. Hence \(p\)
is a unit modulo \(M_g\).

Consider any occurring exponent \(m\) for which \(p\ne1\bmod m\).
If a triple of this exponent has at most one full entry, then
a multiplier preserving it must fix every nonfull entry, since
two different entries in the same proper cyclic subgroup could
not generate \(G\). It must then also fix the remaining entry
by the sum relation and be the identity. Three full entries
would give \(m=2g+1\), already excluded by the triple
\((1,1,-2)\). Thus Theorem~\ref{FourierLemma} forces every
triple of this exponent to have two full entries exchanged
by \(p\). Normalize to \((1,r,-1-r)\)
in the cyclic group and put \(h=\gcd(m,1+r)>1\) and \(t=m/h\ge2\).
By \eqref{rh},
\begin{equation}\label{ht}
 m=2g+h,\qquad h\mid 2g,\qquad t=1+2g/h .
\end{equation}
All the choices
\[
 r=hj-1\bmod m,\qquad j\bmod t,\quad
 \gcd(j,t)=\gcd(hj-1,t)=1
\]
give triples of this genus. Each would have to satisfy \(r=p\bmod m\).
Thus there is just one choice. The number of choices is
\begin{equation}\label{choices}
 \prod_{q^s\parallel t}q^{s-1}
                 (q-2+\mathbf 1_{\{q\mid h\}}),
\end{equation}
where \(q\) runs over primes. Indeed modulo \(q\) the residue zero
is forbidden, and \(h^{-1}\) is forbidden when it exists.
Equality to one forces \(t=2,3\) or \(6\). Hence
\(h=2g,g\) or \(2g/5\), respectively, and \(p=-1\bmod h\).

At exponent \(4g\), the triple in Lemma~\ref{order} gives
\(p\equiv1\) or \(2g-1\bmod4g\). In the first case no moved exponent
is possible since each candidate \(h>2\) divides \(2g\).
In the second case \(p=-1\bmod 2g\). If \(g\) is even,
take \(h=4\) in \eqref{ht}. If \(g\) is odd composite, take a prime
divisor \(h\le\sqrt g\) of \(g\). In each case \(t>6\) and
\eqref{choices} is positive, since either \(h\) is even or \(t\)
is odd. There are then at least two choices. This would require
\(p=1\bmod(2g+h)\), contradicting \(p=-1\bmod h\).

Only prime \(g\) remains. The possible moved exponents above are now
\(3g,4g\). In each the exchange fixes the third entry of order \(3\)
or \(2\), and \(p=2g-1\bmod 4g\) also gives \(p=1\bmod4\).
Thus \(p=1\bmod(M_g/g)\) and \(p=-1\bmod g\). Proposition~\ref{ordinary}
completes the proof.
\end{proof}

\section{An exact finite calculation}\label{finite}

We describe the finite proof in sufficient detail to reproduce it
with integer arithmetic. The accompanying files in \texttt{anc/}
use only the Python standard library. The programs
\texttt{characters.py} and \texttt{reciprocity.py} use different
parametrizations and different evaluations of \(A\).
Both feed the same Chinese remainder calculation in \texttt{check.py}.

\subsection{Subgroups and residues}

For each \(2\le g\le1999\) and each occurring exponent \(m\), let
\(T_{g,m}\) be the units \(u\bmod m\) for which \emph{every} triple
of that exponent and genus satisfies the following test, with \(A=A(u)\).
\begin{equation}\label{test}
\begin{array}{rl}
 A=0 & (2\le g\le72),\\
 A(A+1)/2\le3g-3 & (73\le g\le152),\\
 \lfloor(A+1)^2/4\rfloor\le3g-3 & (153\le g\le1999).
\end{array}
\end{equation}
Thus exclusion from one local set supplies a witness. We include
the two boundary genera in the stronger tests to detect the
obstructions explicitly.

Write \(N=em\) with \(e\mid m\), since \(G\) has at most two
generators. Its character group embeds by evaluation on \(a,b\)
as a subgroup \(L\subset(\ZZ/m\ZZ)^2\) of index \(k=m/e\). Conversely
each subgroup of exponent \(m\) gives a triple on its dual, with third
coordinate minus the sum of the first two. Lift \(L\) to a lattice
in \(\ZZ^2\) with basis
\[
 (a_0,r),\quad (0,c_0),\qquad a_0c_0=k,\qquad 0\le r<c_0.
\]
Every such lattice contains \(m\ZZ^2\). The subgroup has exponent
\(m\) exactly when \(\gcd(a_0,r,c_0)=1\), by taking the common divisor
of all coordinates and \(m\). Put \(b_0=\gcd(r,c_0)\) and
\(d_0=\gcd(a_0+r,c_0)\). The three inertia orders are \(m/a_0,m/b_0,
m/d_0\). We may order the coordinates so that \(a_0\ge b_0\ge d_0\).
Equation~\eqref{rh} becomes
\begin{equation}\label{enum}
 2g-2=e(m-a_0-b_0-d_0).
\end{equation}
A zero inertia entry cannot occur in positive genus in this formula.

Loop over \(3\le m\le8000\), \(e\mid m\) with \(em\le8000\), then
over \(a_0\mid k\) and \(0\le r<c_0=k/a_0\) subject to the preceding
conditions. By Lemma~\ref{order} these loops suffice, and exponent two
gives no positive genus. For each retained lattice use precisely the
pairs of integers
\[
 x=i a_0,\qquad y\equiv ir\bmod c_0,\qquad
 x>0,\quad y>0,\quad x+y<m.
\]
These are the \(g\) elements of \(H\). Count the pairs with
\((ux\bmod m)+(uy\bmod m)>m\) using least nonnegative residues.
This is \(A(u)\). Delete \(u\) as soon as \eqref{test} fails.

For speed the direct computation stores residues for different units
in separate base-\(2^{16}\) digits of one integer. For a sum \(s\)
of two least residues and \(b=m\) or \(m+1\), the high bit of
\(s+2^{15}-b\) tests \(s\ge b\). This value lies between \(0\) and
\(2^{16}-1\) since \(m\le8000\). The first test allows reduction
modulo \(m\) by at most one subtraction, the second counts sign
changes. Counts are at most \(1999\), so all digit operations are
independent.

Finally intersect the local restrictions by the Chinese remainder
theorem. Start at the zero residue modulo one. When combining
\(x\bmod D\) with \(y\bmod m\), discard the pair unless
\(d=\gcd(D,m)\) divides \(y-x\). Otherwise retain the class
\[
 x+D\left(\frac{y-x}{d}(D/d)^{-1}\bmod(m/d)\right)
                  \pmod{\lcm(D,m)} .
\]
For \(m/d=1\) the expression in parentheses is zero.

\begin{proposition}\label{finiteprop}
For \(2\le g\le1999\), the two local sets at \(2g+1,2g+2\) both
equal \(\{1\}\). The intersection of all local restrictions modulo
\(M_g\) is \(E_g\), with just the following additions.
\[
\begin{array}{rrl}
\toprule
 g & M_g & \text{extra classes}\\
\midrule
 73 & 5\,078\,548\,767\,600 & E_g+M_g/2\\
 153 & 132\,500\,403\,715\,680 & \{1+M_g/2\}\\
\bottomrule
\end{array}
\]
\end{proposition}
\begin{proof}
The loops above give \(70\,162\) genus and exponent pairs, with
\(73\,799\) surviving local residues including the identities.
Combining in order of increasing local set size, breaking ties by
smaller modulus, gives at most four classes at any step.
\texttt{check.py} compares the two specified local sets and the final
intersection with the stated values for each genus. The two local
computations agree byte for byte. Use \texttt{python3 anc/verify.py} for the computation with
Dedekind sums and add \texttt{--direct} for the character counts.
The option \texttt{--table} prints the local rows in order of exponent,
then genus, with the surviving residues in increasing order.
\end{proof}

\subsection{A second computation}

Here are details of the independent local check. The reduction of
\(L\) modulo \(k\) is a cyclic subgroup generated by a primitive
vector, since the quotient \(\ZZ^2/L_{\rm lift}\) is cyclic of
order \(k\) by the lattice gcd condition. Conversely the inverse image
of any such subgroup gives an admissible \(L\). Let
\((h_1,h_2,h_3)=(a_0,b_0,d_0)\). These are the gcds of the three
coordinates of a generator with \(k\). They are pairwise coprime,
their product divides \(k\), and if \(k\) is even one is even.
Enumerate the ordered divisors satisfying these tests and
\eqref{enum}. Normalize a generator by a unit modulo \(k\) so that
it is
\[
 (\gamma_1,\gamma_2,\gamma_3)=(h_1,t,-h_1-t)\pmod k .
\]
Indeed the units act transitively on elements of a given gcd.
Try \(0\le t<k\) with the other two required gcds. This also checks
realizability of the enumerated orders.

For coprime \(v,n\), let \(s(v,n)=\sum_{j\bmod n} B(j/n)B(vj/n)\),
with \(s(v,1)=0\). The correlation identity
\begin{equation}\label{corr}
 A(u)=g/2-\sum_{\chi\in\widehat G} f(\chi)f(u\chi)
\end{equation}
follows by counting the \(2A(u)\) sign changes. Expanding the sum
gives nine terms. The three diagonal terms are
\(e h_i\,s(u,m/h_i)\), by projection to one coordinate.
For \(i\ne j\), put \(n=k/(h_i h_j)\), \(v_i=\gamma_i/h_i\) and
\(v_j=\gamma_j/h_j\). The term is
\begin{equation}\label{ded}
 s(u v_j v_i^{-1},n).
\end{equation}
To see this, write the two coordinates as \(h_i z_i,h_j z_j\)
modulo \(m\). They satisfy \(z_j\equiv v_jv_i^{-1}z_i\bmod n\).
The relation is sufficient since it gives
\((m/h_i)(m/h_j)/n=em\) pairs and projection to any two
coordinates is injective. Sum over the lifts of \(z_i,z_j\) by
\(\sum_{r=0}^{q-1}B((x+r)/q)=B(x)\), using that \(u\) is a unit.
This gives \eqref{ded}, including zero when \(n=1\).

For a Euclidean recursion use \(R(v,n)=12n\,s(v,n)\). With
\(0<v<n\), Dedekind reciprocity \cite[Theorem~2.2]{BR} gives
\[
 vR(v,n)=v^2+n^2+1-3nv-nR(n\bmod v,v).
\]
All divisions are exact. The code evaluates \eqref{corr} after
multiplication by \(12m\). The first calculation uses only residue
products and counts and is independent of reciprocity.

\section{Sharpness and completion of the proof}\label{sharp}

We finish with an explicit count at the two boundaries. Set
\[
 (g,s)=(73,8)\quad\text{or}\quad(153,16).
\]
Thus \(g=10s-7\). For \(p\) in any of the extra classes of
Proposition~\ref{finiteprop}, the prime is \(1\bmod(2g+2)\), so
all covers are tame. The highest power of two in \(M_g\) is \(2s\).
Only one exponent is divisible by \(2s\), namely \(m=10s\).
For a short check, loop over multiples \(N\) of \(2s\) between
\(2g+1\) and \(4g+4\) and over three nondecreasing divisors
\(n_i>1\) of \(N\) satisfying \eqref{rh}. Require each pair to have
the same least common multiple and each pairwise product to be
divisible by \(N\). The resulting list is
\[
\begin{array}{rrlr}
\toprule
 g&N&(n_1,n_2,n_3)&\lcm(n_1,n_2)\\
\midrule
73&160&(16,40,80)&80\\
  &160&(20,40,40)&40\\
  &176&(8,22,88)&88\\
\midrule
153&320&(32,80,160)&160\\
   &320&(40,80,80)&80\\
   &352&(8,176,176)&176\\
   &416&(4,104,104)&104\\
\bottomrule
\end{array}
\]
At every exponent other than \(10s\), the extra classes agree with
ordinary classes. At \(10s\) they give \(p=1+5s\bmod 10s\),
since \(10s\) has the full \(2\)-part of \(M_g\) and is
prime to \(g\).
The lattice parameters are
\[
 e=2,\quad (a_0,b_0,d_0)=(5,2,1),\quad c_0=s,\qquad
 0\le r<s,\quad r\equiv 2\bmod4 .
\]
In particular there are two choices of \(r\) at genus \(73\)
and four at genus \(153\), and every one is realized. For \((x,y,z)\) in \(H\) with \(x=5i\),
\(y\equiv ri\bmod s\), \(z=10s-x-y\), the coordinate \(y\) is even.
Multiplication by \(p\) fixes even entries and adds \(5s\) modulo
\(10s\) to odd entries. The sum rises from \(10s\) to \(20s\)
precisely when \(x,z\) are odd and both below \(5s\). Hence
\(i=1,3,\ldots,s-1\), and
\[
              5s-x<y<10s-x .
\]
This interval has length \(5s\) with odd endpoints. It contains
exactly five integers in the required even class modulo \(s\).
Consequently \(A=5s/2\). Since \(p^2=1\bmod 10s\), both bounds of
Lemma~\ref{strata} are exact. We obtain
\[
\begin{array}{rrrrr}
\toprule
g&A&c_{\rm N}&c_{\rm EO}&3g-3\\
\midrule
73&20&110&210&216\\
153&40&420&820&456\\
\bottomrule
\end{array}
\]
Each progression is a unit class and contains infinitely many primes.
This proves sharpness. In particular nonordinary covers exist in
all the extra classes and the Ekedahl--Oort condition holds in the
extra class at genus \(153\).

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
For \(p\mid M_g\) the same choice between \(2g+1\) and \(2g+2\)
as in Proposition~\ref{large} works in the finite range by
Proposition~\ref{finiteprop}. For \(p\nmid M_g\) outside the
intersection in that proposition, a failed test in \eqref{test}
gives the required cover by Lemmas~\ref{rank} and~\ref{strata}.
The explicit counts just made handle the extra classes.
Propositions~\ref{ordinary} and~\ref{large} give all remaining cases.
\end{proof}

\clearpage
\paragraph{Verification and authorship.}
From the root of the source archive run the following commands
with Python 3.10 or later and assertions enabled.
\begin{quote}\small\ttfamily
python3 anc/verify.py\\
python3 anc/verify.py --direct\\
python3 anc/examples.py
\end{quote}
The first two programs check Proposition~\ref{finiteprop} and print
the SHA-256 digest of the local rows. The third enumerates generating
pairs directly in products of cyclic groups for the exceptional tests
in genera \(2,19,73,153\). These programs verify finite data only.

OpenAI Codex generated the arguments, text and programs and assisted
with the literature search and checks. No part of this contribution
has been checked and understood by a human. The contributor is
\href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long
(ORCID 0009-0002-7614-381X)}.

\end{document}